\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Posets whose promotion Markov chain has linear eigenvalues}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\LL}{\mathcal L}
\newcommand{\CC}{\mathbb C}
\newcommand{\TT}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\newcommand{\fix}{\operatorname{fix}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Promotion chains with linear eigenvalues]{Posets whose promotion Markov chain has linear eigenvalues}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Ayyer, Klee and Schilling introduced a Markov chain on the linear extensions of a finite poset $P$: every element
$p$ has a weight $x_p$, and a step promotes the letter $p$ with probability $x_p$. If $P$ is a rooted forest, the
eigenvalues of the transition matrix are sums of weights. In 2014 they asked for which posets all eigenvalues are
linear in the weights, and conjectured that then all coefficients are $0$, $1$ or $-1$ and every element has at most
two covers. We prove that the eigenvalues are linear if and only if the pairs of incomparable elements with a common
lower bound are pairwise disjoint, or equivalently, if $P$ has no convex subposet isomorphic to one of three posets
with four, four and five elements. This proves the two statements above, gives the right form of a third part of the
conjecture, and contains a conjecture of Poznanovi\'c and Stasikelis on posets of height two. We also give the
multiplicities of all eigenvalues, and show that in all these cases the moves can be brought to triangular form
simultaneously. The proof counts the fixed points of products of moves. For the converse we show that convex
subposets inherit linear eigenvalues.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The promotion chain}

Let $P$ be a finite poset with $n$ elements. We write a linear extension of $P$ as a word $w=w_1w_2\cdots w_n$ in
which every element of $P$ occurs once and in which $w_i<w_j$ in $P$ implies $i<j$. The elements of $P$ are the
letters of these words. Let $\LL(P)$ be the set of the words and $e(P)$ their number. For $1\le i\le n-1$ let $\tau_i$
be the map from $\LL(P)$ to itself that exchanges the letters $w_i$ and $w_{i+1}$ if they are incomparable in $P$, and
leaves $w$ as it is otherwise. We write maps to the right of their argument, so that products of maps are read from
left to right. For $p\in P$ let $G_p$ be the map from $\LL(P)$ to itself with
\[
  wG_p=w\,\tau_i\,\tau_{i+1}\cdots\tau_{n-1},\qquad\text{where $p$ is the letter $w_i$ of $w$.}
\]
So the letter $p$ walks to the right. When the next letter is above $p$, then $p$ stops, and this letter walks on in
its place. If $p$ is the first letter of $w$, then $w\mapsto wG_p$ is Sch\"utzenberger's promotion \cite{Schutz}.

Let $x_p$, $p\in P$, be indeterminates, the \emph{weights}. The \emph{promotion matrix} of $P$ is
\begin{equation}\label{eq:M}
  M=M^P=\sum_{p\in P}x_pG_p .
\end{equation}
Here $G_p$ also stands for the matrix of the map. Its rows and columns belong to the words in $\LL(P)$, and the entry
in row $w$ and column $w'$ is $1$ if $wG_p=w'$, and $0$ otherwise. If the weights are nonnegative numbers with sum $1$,
then $M$ is the transition matrix of a Markov chain on $\LL(P)$, the \emph{promotion chain} of Ayyer, Klee and Schilling
\cite{AKS1}: choose a letter $p$ with probability $x_p$ and go from $w$ to $wG_p$. If $P$ is an antichain, then $G_p$
moves the letter $p$ to the end of the word. In this case the chain is known as the Tsetlin library.

\begin{example}\label{ex:first}
Let $P_0$ be the poset in Figure~\ref{fig:posets}. It has $18$ linear extensions. In the word $w=126354$ the letter $1$
is stopped at once, because $1<2$. The letter $2$ walks on. It passes $6$ and $3$ and is stopped by $5$. The letter $5$
passes $4$ and reaches the end. So $wG_1=163245$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.8,v/.style={circle,fill,inner sep=1.4pt}]
  \node[v,label=below:{$1$}] (p1) at (1.7,0) {};
  \node[v,label=left:{$2$}] (p2) at (1.2,1) {};
  \node[v,label=right:{$3$}] (p3) at (2.2,1) {};
  \node[v,label=above:{$4$}] (p4) at (1.2,2) {};
  \node[v,label=above:{$5$}] (p5) at (2.2,2) {};
  \node[v,label=left:{$6$}] (p6) at (0,1) {};
  \draw (p1)--(p2);
  \draw (p1)--(p3);
  \draw (p2)--(p4);
  \draw (p2)--(p5);
  \draw (p3)--(p4);
  \draw (p3)--(p5);
  \draw (p6)--(p4);
  \node at (1.7,-1.2) {$P_0$};
  \node[v,label=below:{$j$}] (y0) at (6.5,0) {};
  \node[v,label=above:{$c_1$}] (y1) at (5.5,1) {};
  \node[v,label=above:{$c_2$}] (y2) at (6.5,1) {};
  \node[v,label=above:{$c_3$}] (y3) at (7.5,1) {};
  \draw (y0)--(y1);
  \draw (y0)--(y2);
  \draw (y0)--(y3);
  \node at (6.5,-1.2) {$Y$};
  \node[v,label=below:{$j$}] (h0) at (10.5,0) {};
  \node[v,label=left:{$b$}] (h1) at (10,1) {};
  \node[v,label=right:{$c$}] (h2) at (11,1) {};
  \node[v,label=left:{$d$}] (h3) at (10,2) {};
  \draw (h0)--(h1);
  \draw (h0)--(h2);
  \draw (h1)--(h3);
  \node at (10.5,-1.2) {$H$};
  \node[v,label=below:{$j$}] (w0) at (14,0) {};
  \node[v,label=below:{$j'$}] (w1) at (15,0) {};
  \node[v,label=above:{$c$}] (w2) at (13.5,1) {};
  \node[v,label=above:{$b$}] (w3) at (14.5,1) {};
  \node[v,label=above:{$c'$}] (w4) at (15.5,1) {};
  \draw (w0)--(w2);
  \draw (w0)--(w3);
  \draw (w1)--(w3);
  \draw (w1)--(w4);
  \node at (14.5,-1.2) {$W$};
\end{tikzpicture}
\caption{The poset $P_0$ of Example~\ref{ex:first}, and the three forbidden convex subposets $Y$, $H$, $W$ of
Theorem~\ref{thm:main}.}
\label{fig:posets}
\end{figure}

\subsection{The question}

For an antichain the eigenvalues of $M$ are sums of weights. This was found independently by Donnelly \cite{Donnelly},
Kapoor and Reingold \cite{KR}, and Phatarfod \cite{Phatarfod}. Ayyer, Klee and Schilling \cite[Theorem 5.2]{AKS1}
generalized it to \emph{rooted forests}, which are the posets in which every element has at most one cover. In this case the
eigenvalues of $M$ are the sums $x_X=\sum_{p\in X}x_p$ over the up-sets $X$ of $P$, that is, over the sets that contain with
every element all elements above it, with explicit multiplicities. They observed that the eigenvalues of some other posets are
linear in the weights too, now with negative coefficients, and that this is not so if one element is covered by three others
and there are no other relations. So they asked for a classification of the posets for which all eigenvalues are linear in the
weights, and for the multiplicities in these cases \cite[Section 7]{AKS1}, \cite[Section 7]{AKS2}. From the data of all posets
with at most $7$ elements they derived a conjecture.

\begin{conjecture}[Ayyer, Klee and Schilling {\cite[Conjecture 7.1]{AKS2}}]\label{conj:AKS}
Let $P$ be a finite poset that is not a rooted forest, and suppose that all eigenvalues of $M^P$ are linear in the
weights. Then the following hold.
\begin{enumerate}
\item[(1)] The coefficients of the weights in the eigenvalues are $0$, $1$ or $-1$.
\item[(2)] Every element of $P$ has at most two covers.
\item[(3)] If $x_p$ has the coefficient $-1$ in some eigenvalue, then $p$ has two covers or one of its covers has two
covers.
\end{enumerate}
\end{conjecture}

Let $+$ denote the disjoint union and $\oplus$ the ordinal sum of posets. A \emph{ladder} is an ordinal sum
$R_1\oplus R_2\oplus\dots\oplus R_s$ of antichains $R_i$ with one or two elements, its \emph{rungs}. The empty poset is
a ladder with $s=0$. Poznanovi\'c and Stasikelis \cite[Theorem 5]{PS1} proved that the eigenvalues are linear for all
posets
\begin{equation}\label{eq:FL}
  F_1\oplus L_1+F_2\oplus L_2+\dots+F_k\oplus L_k
\end{equation}
with rooted forests $F_i$ and ladders $L_i$, and they gave a rule for computing them. Their Example 12 shows that part
(3) of Conjecture~\ref{conj:AKS} is false. Let $A_i$ be the antichain with $i$ elements. They also proved linearity for
the poset that is left if one covering relation of $A_k\oplus A_2$ is removed, and conjectured that any set of these
relations can be removed.

\begin{conjecture}[Poznanovi\'c and Stasikelis {\cite[Conjecture 26]{PS1}}]\label{conj:PS}
If the Hasse diagram of $P$ is contained in the Hasse diagram of $A_k\oplus A_2$, then the characteristic polynomial of
$M^P$ is a product of linear factors.
\end{conjecture}

In a second paper \cite{PS2} they showed that for the posets \eqref{eq:FL} the maps $G_p$ generate a monoid of a kind for
which Steinberg \cite{St1,St2} had determined the eigenvalues of random walks, see Remark~\ref{rem:monoid}. Numbers of
statements and sections in \cite{AKS1,AKS2,AMSV,PS1,PS2,St2} refer to the versions on arXiv.

\subsection{Results}

We say that $M^P$ \emph{has linear eigenvalues} if $\det(z-M^P)$ is a product of factors $z-f$ in which every
$f=\sum_{p\in P}c_px_p$ is a linear form with complex coefficients. If the weights are restricted by $\sum_px_p=1$, as
for a Markov chain, then the meaning is the same, because $M^P$ is homogeneous in the weights. A \emph{twin pair} of $P$
is a set $\{b,c\}$ of two incomparable elements of $P$ that have a common lower bound in $P$. A subset $C$ of $P$ with
the induced order is a \emph{convex subposet} if $a<q<b$ with $a,b\in C$ and $q\in P$ implies $q\in C$.

\begin{theorem}\label{thm:main}
For every finite poset $P$ the following statements are equivalent.
\begin{enumerate}
\item[(a)] The matrix $M^P$ has linear eigenvalues.
\item[(b)] There is a basis of $\CC^{\LL(P)}$ in which all matrices $G_p$, $p\in P$, are upper triangular.
\item[(c)] No convex subposet of $P$ is isomorphic to one of the posets $Y$, $H$, $W$ in Figure~\ref{fig:posets}.
\item[(d)] Any two different twin pairs of $P$ are disjoint.
\end{enumerate}
\end{theorem}

This answers the question of Ayyer, Klee and Schilling. In each of the posets $Y$, $H$ and $W$ two different twin pairs have an
element in common. Their running example, the poset with the relations $1<3$, $1<4$ and $2<3$, has the only twin pair $\{3,4\}$,
so its eigenvalues are linear. Of the $16$ posets with four elements only $Y$ and $H$ do not have linear eigenvalues, in
agreement with \cite[Table 2]{AKS2}. Condition (d) implies that the elements above any given element form a ladder
(Lemma~\ref{lem:ladder}). Statement (b) is formally stronger than (a). Poznanovi\'c and Stasikelis needed it in their proof and
did not know whether it is necessary \cite[Remark 11]{PS1}. By the theorem it holds whenever the eigenvalues are linear.

For the multiplicities we need some notation. For $S\subseteq P$ let $S^+$ be the up-set generated by $S$, that is, the
set of all $q\in P$ with $q\ge p$ for some $p\in S$. Let $\TT(S)$ be the set of all twin pairs $\{b,c\}\subseteq S^+$ such
that no $p\in S$ satisfies exactly one of the two relations $p\le b$ and $p\le c$. For a set $A$ of twin pairs and
$p\in P$ let $\eps_A(p)=(-1)^i$, where $i$ is the number of twin pairs $\{b,c\}\in A$ with $p<b$ and $p<c$. We put
$e(\emptyset)=1$.

\begin{theorem}\label{thm:mult}
Suppose that $P$ satisfies the conditions in Theorem~\ref{thm:main}. Then the coefficients of the weights in the
eigenvalues of $M^P$ are $0$, $1$ or $-1$. Let $X\subseteq P$ and $c_p\in\{1,-1\}$ for $p\in X$. The multiplicity of
$f=\sum_{p\in X}c_px_p$ as an eigenvalue of $M^P$ is
\begin{equation}\label{eq:mult}
  \mu(f)=\sum_{X\subseteq S\subseteq P}(-1)^{|S\setminus X|}\,e(P\setminus S^+)\,
  \bigl|\{A\subseteq\TT(S):\eps_A(p)=c_p\text{ for all }p\in X\}\bigr| .
\end{equation}
In particular, the multiplicity of the eigenvalue $0$ is $\sum_{S\subseteq P}(-1)^{|S|}\,2^{|\TT(S)|}\,e(P\setminus S^+)$.
\end{theorem}

\begin{corollary}\label{cor:conj}
Suppose that $P$ satisfies the conditions in Theorem~\ref{thm:main}. Then every element of $P$ has at most two covers.
For $p\in P$ the weight $x_p$ has the coefficient $-1$ in some eigenvalue of $M^P$ if and only if $p$ or an element above
$p$ has two covers.
\end{corollary}

So parts (1) and (2) of Conjecture~\ref{conj:AKS} are true. Part (3) becomes true if we replace the covers of $p$ by all
elements above $p$, and in this form the converse holds as well. The smallest poset for which part (3) fails is given by
the relations $1<2<3<4$ and $3<5$. Its eigenvalues are $x_1+x_2+x_3+x_4+x_5$ and $-x_1-x_2-x_3$, but neither $1$ nor its
only cover $2$ has two covers.

Conjecture~\ref{conj:PS} follows from Theorem~\ref{thm:main} at once: if the Hasse diagram of $P$ is contained in that of
$A_k\oplus A_2$, then only the two upper elements can form a twin pair, and (d) is satisfied. In Section~\ref{sec:height2}
we compute the multiplicities for these posets. The posets \eqref{eq:FL} satisfy (d) too, because their twin pairs are
rungs of the ladders $L_i$.

\subsection{The idea of the proof}

The trace of a product of moves $G_p$ is the number of its fixed points. If (d) holds, then this number depends only on how
often each letter occurs in the product, not on the order of the factors (Proposition~\ref{prop:fix}). A standard argument then
gives the triangular form in (b), and the traces of the powers of $M$ give the multiplicities (Section~\ref{sec:eigenvalues}).
For the converse we show in Section~\ref{sec:convex} that convex subposets inherit linear eigenvalues, and that $Y$, $H$ and
$W$ do not have linear eigenvalues. The combinatorial step from (c) to (d) is in Section~\ref{sec:proof}.
Section~\ref{sec:complements} contains examples.

\section{The moves}\label{sec:moves}

For $p\in P$ let $P_{>p}$ be the set of all elements above $p$, and let $P_{\ge p}=P_{>p}\cup\{p\}$.

\begin{lemma}\label{lem:slide}
Let $P$ be a finite poset, $w\in\LL(P)$ and $p\in P$. Put $y_0=p$. As long as $P_{>y_i}$ is not empty, let $y_{i+1}$ be the
first letter of $w$ that lies in $P_{>y_i}$. Let $y_s$ be the last letter that we get in this way. Write
$w=A_0\,y_0\,A_1\,y_1\,A_2\cdots A_s\,y_s\,A_{s+1}$ with words $A_i$, which may be empty. Then
\begin{equation}\label{eq:slide}
  wG_p=A_0\,A_1\,y_0\,A_2\,y_1\cdots A_s\,y_{s-1}\,A_{s+1}\,y_s .
\end{equation}
\end{lemma}

\begin{proof}
The maps $\tau_i,\tau_{i+1},\dots$ carry the letter $p$ to the right past all letters that are incomparable to it. No
letter behind $p$ is below $p$. So $p$ is stopped by the first letter above it, which is $y_1$, and it stays directly in
front of $y_1$. The next map compares $y_1$ with the letter behind it. So from now on $y_1$ is carried to the right until
it meets $y_2$, and so on. No letter is above $y_s$, and this letter is carried to the end.
\end{proof}

We say that $G_p$ \emph{relocates} the letters $y_0,\dots,y_s$ in $w$. They form a chain $y_0<y_1<\dots<y_s$ in
$P_{\ge p}$. For $i<s$ we say that $y_i$ \emph{comes to the place of} $y_{i+1}$, and we say that $y_s$ \emph{comes to the
end}. The following is clear from \eqref{eq:slide}.
\begin{enumerate}
\item[(R1)] The letters that are not relocated keep their relative order.
\item[(R2)] Let $q$ be a letter that is not relocated. If $y_i$ comes to the place of $y_{i+1}$, then $q$ stands before $y_i$ in
$wG_p$ if and only if it stands before $y_{i+1}$ in $w$. In particular, if $q$ stands before a relocated letter in $w$, then it
does so in $wG_p$ too.
\end{enumerate}

From here to the end of Section~\ref{sec:eigenvalues} we assume that $P$ satisfies condition (d) of
Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:ladder}
\begin{enumerate}
\item[(a)] For every $p\in P$ the poset $P_{>p}$ is a ladder.
\item[(b)] Let $\{b,c\}$ be a twin pair. Then $P_{>b}=P_{>c}$, and $\{b,c\}$ is a rung of $P_{>p}$ for every common lower
bound $p$ of $b$ and $c$.
\item[(c)] Let $R_1,\dots,R_s$ be the rungs of $P_{>p}$ from bottom to top. The letters that $G_p$ relocates in $w$ are
$p$ and, for each $i$, the letter of $R_i$ that comes first in $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Two incomparable elements of $P_{>p}$ form a twin pair. So by (d) every element of $P_{>p}$ is incomparable to at most
one other element of $P_{>p}$. Hence $P_{>p}$ is divided into blocks with one or two elements such that two different
elements are incomparable if and only if they form a block. Let $q<r$ for elements $q$ and $r$ of different blocks. If the
block of $q$ has another element $q'$, then $q'<r$, since $r<q'$ would give $q<q'$. In the same way we see that $q$ and $q'$
are below the other element of the block of $r$. So the blocks are linearly ordered, and $P_{>p}$ is their ordinal sum.

(b) Elements of different rungs of the ladder $P_{>p}$ are comparable. So $b$ and $c$ lie in the same rung, and this rung
is $\{b,c\}$. The sets $P_{>b}$ and $P_{>c}$ are contained in $P_{>p}$. Both consist of the elements of the later rungs.

(c) The elements of $P_{>p}$ that are above an element of $R_i$ are those of $R_{i+1},\dots,R_s$. The first of them in $w$
lies in $R_{i+1}$. So the claim follows from Lemma~\ref{lem:slide}.
\end{proof}

Let $t=\{b,c\}$ be a twin pair. We call $p\in P$ a \emph{flipper} of $t$ if $p<b$ and $p<c$, and a \emph{setter} of $t$ if
exactly one of the relations $p\le b$ and $p\le c$ holds. So $b$ and $c$ themselves are setters of $t$. The order in
which $b$ and $c$ occur in a word $w$ is called the \emph{orientation} of $t$ in $w$.

\begin{lemma}\label{lem:orientation}
Let $t=\{b,c\}$ be a twin pair, $w\in\LL(P)$ and $p\in P$.
\begin{enumerate}
\item[(a)] If $p$ is a flipper of $t$, then $G_p$ relocates that one of the letters $b$ and $c$ that comes first in $w$,
and not the other one. The orientation of $t$ in $wG_p$ is opposite to that in $w$.
\item[(b)] If $p$ is a setter of $t$ and $p\le b$, then $G_p$ relocates $b$ and not $c$, and in $wG_p$ the letter $c$ stands
before $b$.
\item[(c)] Otherwise $G_p$ relocates neither $b$ nor $c$, and $t$ has the same orientation in $w$ and in $wG_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:ladder}, $\{b,c\}$ is a rung of $P_{>p}$, and the first claim holds. Let $b$ be the letter that is
relocated. If it comes to the end, then $c$ stands before $b$ in $wG_p$. Otherwise $b$ comes to the place of a letter $d$
above $b$. Then $d$ is above $c$ too, so $c$ stands before $d$ in $w$. By (R2) it stands before $b$ in $wG_p$.

(b) We have $c\notin P_{\ge p}$, so $c$ is not relocated. If $p\ne b$, then $\{b\}$ is a rung of $P_{>p}$. Indeed, a rung
$\{b,b'\}$ would be a twin pair with $b'\ne c$, and this contradicts (d). So $b$ is relocated in any case. The rest is
shown as in (a).

(c) Neither $b$ nor $c$ lies in $P_{\ge p}$, and the claim follows from (R1).
\end{proof}

Let $m$ be a product of maps $G_p$. By the lemma the orientation of $t$ in $wm$ depends only on $m$ and on the
orientation of $t$ in $w$. If no setter of $t$ occurs in the product, then
\begin{equation}\label{eq:flip}
  \text{$m$ reverses the orientation of $t$ once for every factor $G_p$ for which $p$ is a flipper of $t$.}
\end{equation}

\section{Fixed points of products}\label{sec:fixed}

In this section $m=G_{z_1}G_{z_2}\cdots G_{z_r}$ is a product of $r\ge1$ maps, $S=\{z_1,\dots,z_r\}$ is the set of its
letters, and $R=P\setminus S^+$. In the new words, $\TT(S)$ is the set of all twin pairs that are contained in $S^+$ and have
no setter in $S$. We apply $m$ again and again to a word $w$, and we call each application a \emph{pass}. This is a sequence
of moves $G_{z_1},\dots,G_{z_r},G_{z_1},\dots$, in which any $r$ consecutive moves contain all $G_z$ with $z\in S$. The letters
of $R$ are never relocated.

\begin{lemma}\label{lem:passes}
\begin{enumerate}
\item[(a)] For every $y\in S^+$, any $2r$ consecutive moves of the sequence contain a move that relocates $y$.
\item[(b)] If $k\ge2n$, then in $wm^k$ all letters of $R$ stand before all letters of $S^+$, in the same order as in $w$.
\item[(c)] If $k\ge4n$, then $wm^k$ depends only on $m$, on $k$, on the order of the letters of $R$ in $w$, and on the
orientations in $w$ of the twin pairs in $\TT(S)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose $z\in S$ with $z\le y$. If $y=z$, or if $\{y\}$ is a rung of $P_{>z}$, then every move $G_z$ relocates $y$.
Otherwise $P_{>z}$ has a rung $\{y,y'\}$, and $z$ is a flipper of this twin pair. Suppose that none of the $2r$ moves
relocates $y$. Then a move $G_z$ among the first $r$ of them relocates $y'$, and afterwards $y$ stands before $y'$. By
Lemma~\ref{lem:orientation} this order can change only in a move that relocates $y$. So $y$ still stands before $y'$ when $G_z$
occurs among the last $r$ moves. But then this move relocates $y$, a contradiction.

(b) The letters of $R$ keep their order by (R1). For $y\in S^+$ let $s(y)$ be the number of rungs of $P_{>y}$. We show by
induction on $s(y)$ that $y$ stands behind all letters of $R$ after $2(s(y)+1)\le2n$ passes. By (R2) this remains so. If
$s(y)=0$, then $y$ comes to the end when it is relocated, and by (a) this happens within the first two passes. Let $s(y)>0$.
The letters $d$ in the first rung of $P_{>y}$ lie in $S^+$ and have $s(d)=s(y)-1$. So after $2s(y)$ passes they stand behind all
letters of $R$. Within the next two passes $y$ is relocated. It comes to the place of such a letter $d$, and by (R2) it then
stands behind all letters of $R$.

(c) By (b) we only have to consider the order of the letters of $S^+$. Let $w$ and $w'$ be two words in which every twin
pair in $\TT(S)$ has the same orientation, and apply the $k$ passes to both of them. By Lemma~\ref{lem:orientation} the pairs in
$\TT(S)$ have the same orientation in both runs at all times. Any other twin pair in $S^+$ has a setter $z\in S$, and as soon as
$G_z$ has occurred, it has the same orientation in both runs too. So after the first pass all twin pairs in $S^+$ have the same
orientations in both runs. By Lemma~\ref{lem:ladder}(c) these orientations determine which letters a move $G_z$ with $z\in S$
relocates. So after the first pass every move relocates the same letters in both runs, and each of them comes to the end in both
runs or to the place of the same letter.

Let $y$ and $y'$ be two letters of $S^+$. We have to show that their order after the $k$ passes is the same in both runs.
This is clear if they are comparable. If not, then no move relocates both of them, because the letters that a move
relocates form a chain. We go back from the end to the last move that relocates one of them, say $y$. If $y$ comes to the end
in this move, then $y'$ stands before $y$ at the end of both runs. Otherwise $y$ comes to the place of a letter $d$ above
$y$. By (R2), $y'$ stands before $y$ at the end if and only if $y'$ stands before $d$ just before this move. Here $d\ne y'$,
because $y$ and $y'$ are incomparable. If $d$ and $y'$ are comparable, then the order is decided, in the same way in both runs.
If not, we continue with the letters $d$ and $y'$ and with the time just before this move. We have $s(d)=s(y)-1$, so
$s(y)+s(y')$ becomes smaller in every step, and after at most $s(y)+s(y')+1\le2n-1$ steps the order is decided. By (a) every
step goes back by at most two passes. Together these are at most $4n-2$ passes, and we do not come back to the first pass.
\end{proof}

Let $\fix(m)$ be the number of words $w\in\LL(P)$ with $wm=w$. For a twin pair $t$ let $r_t$ be the number of indices
$i\in\{1,\dots,r\}$ such that $z_i$ is a flipper of $t$.

\begin{proposition}\label{prop:fix}
For $m=G_{z_1}\cdots G_{z_r}$ with $r\ge1$ and $S=\{z_1,\dots,z_r\}$ we have
\[
  \fix(m)=e(P\setminus S^+)\prod_{t\in\TT(S)}\bigl(1+(-1)^{r_t}\bigr).
\]
In particular, $\fix(m)$ depends only on how often each letter occurs in $z_1,\dots,z_r$, and not on their order.
\end{proposition}

\begin{proof}
Let $k=4n$. If $wm=w$, let $u\in\LL(R)$ be the order of the letters of $R$ in $w$, and let $o$ be the family of the
orientations in $w$ of the twin pairs in $\TT(S)$. These orientations are preserved by $m$. By \eqref{eq:flip}, $m$ reverses
the orientation of $t\in\TT(S)$ exactly $r_t$ times. So $m$ preserves both orientations of $t$ if $r_t$ is even, and none
if $r_t$ is odd. Hence the right side of the formula is the number of all pairs $(u,o)$ of an element $u\in\LL(R)$ and a
family $o$ of orientations that is preserved by $m$. We show that every such pair belongs to exactly one word $w$ with
$wm=w$.

If $wm=w$, then $w=wm^k$, and by Lemma~\ref{lem:passes}(c) this word is determined by $(u,o)$. So there is at most one.
Conversely, let $(u,o)$ be given. There is a linear extension $v$ of $S^+$ in which the twin pairs in $\TT(S)$ have the
orientations $o$. To see this, begin with any linear extension of $S^+$. Suppose that a pair $\{b,c\}$ in $\TT(S)$ has the wrong
orientation, and that $b$ stands before $c$. No letter between $b$ and $c$ is above $b$, because it would be above $c$ too. So we
can move $b$ to the place directly behind $c$. By (d) this does not change the orientation of any other twin pair, and we can
correct one pair after the other. Since $S^+$ is an up-set, $uv$ is a linear extension of $P$. In the words $uv$ and $(uv)m$ the
letters of $R$ have the same order, and the twin pairs in $\TT(S)$ have the same orientations. So Lemma~\ref{lem:passes}(c)
gives $(uv)m^k=(uv)m\,m^k$. This means that the word $w=(uv)m^k$ satisfies $wm=w$, and $(u,o)$ is the pair that belongs to it.
\end{proof}

\section{The eigenvalues}\label{sec:eigenvalues}

\subsection{Triangular form}

\begin{proposition}\label{prop:triangular}
If $P$ satisfies (d), then there is a basis of $\CC^{\LL(P)}$ in which all matrices $G_p$, $p\in P$, are upper
triangular.
\end{proposition}

\begin{proof}
Let $\mathcal A$ be the algebra that is generated by the matrices $G_p$ and the identity. It is spanned by the identity
and the products of the $G_p$. Let $p,q\in P$ and $K=G_pG_q-G_qG_p$. The trace of the matrix of a map is the number of
fixed points of the map. So Proposition~\ref{prop:fix} gives $\tr(Km)=\fix(G_pG_qm)-\fix(G_qG_pm)=0$ for every product $m$ of
maps $G_{p'}$ and for $m=1$. Therefore $K$ lies in the set $I$ of all $a\in\mathcal A$ such that $\tr(ab)=0$ for all
$b\in\mathcal A$. This set is a two-sided ideal of $\mathcal A$. If $a\in I$, then $\tr(a^i)=0$ for all $i\ge1$, and so $a$ is
nilpotent. An ideal of nilpotent elements in a finite-dimensional algebra is nilpotent, so $I^i=0$ for some $i$.

Take a composition series of the $\mathcal A$-module $\CC^{\LL(P)}$, and let $V$ be one of its simple factors. Then $IV$ is a
submodule of $V$, and $IV=V$ is impossible because $I$ is nilpotent. So $IV=0$. In particular, the matrices $G_p$ act on $V$
as commuting operators, and since $V$ is simple, it has dimension $1$. A basis of $\CC^{\LL(P)}$ that is adapted to the
composition series has the required property.
\end{proof}

\subsection{Multiplicities}

\begin{proof}[Proof of Theorem~\ref{thm:mult}]
By Proposition~\ref{prop:triangular} the eigenvalues of $M$ are linear forms, namely the diagonal entries of $M$ in a suitable
basis. Let $\mu(f)$ be the multiplicity of the linear form $f$. Then
\begin{equation}\label{eq:power}
  \tr(M^r)=\sum_f\mu(f)\,f^r\qquad(r\ge0).
\end{equation}
Let $r\ge1$. The matrix $M^r$ is the sum of $x_{z_1}\cdots x_{z_r}\,G_{z_1}\cdots G_{z_r}$ over all sequences
$(z_1,\dots,z_r)$ in $P$. Let $S$ be the set of letters of such a sequence. If we multiply out the product in
Proposition~\ref{prop:fix}, we get
\[
  \tr(G_{z_1}\cdots G_{z_r})=e(P\setminus S^+)\sum_{A\subseteq\TT(S)}\ \prod_{i=1}^r\eps_A(z_i).
\]
For fixed $S$ and $A$ we take the sum of $\prod_i\eps_A(z_i)x_{z_i}$ over all sequences of length $r$ in which exactly the letters
of $S$ occur. By inclusion and exclusion it is $\sum_{X\subseteq S}(-1)^{|S\setminus X|}f_{A,X}^r$ with
$f_{A,X}=\sum_{p\in X}\eps_A(p)\,x_p$. Together this gives
\begin{equation}\label{eq:trace}
  \tr(M^r)=\sum_{S\subseteq P}\ \sum_{A\subseteq\TT(S)}\ \sum_{X\subseteq S}(-1)^{|S\setminus X|}\,e(P\setminus S^+)\,f_{A,X}^r .
\end{equation}
Here we have added the summand for $S=\emptyset$, which is $0$ for $r\ge1$. With it \eqref{eq:trace} is also true for $r=0$, if
$f^0=1$ for all $f$: the sum over $X$ is $0$ for $S\ne\emptyset$, and the summand for $S=\emptyset$ is $e(P)$.

For finitely many different linear forms $f$ the sequences $(f^r)_{r\ge0}$ are linearly independent over the field of
rational functions in the weights, by the Vandermonde determinant. So we can compare \eqref{eq:power} and \eqref{eq:trace}:
the multiplicity $\mu(f)$ is the sum of the numbers $(-1)^{|S\setminus X|}e(P\setminus S^+)$ over all triples $(S,A,X)$ in
\eqref{eq:trace} with $f_{A,X}=f$. In particular, only linear forms with the coefficients $0$, $1$ and $-1$ occur. If $f$ is
given as in the theorem, then $f_{A,X'}=f$ means that $X'=X$ and that $\eps_A(p)=c_p$ for all $p\in X$. This is
\eqref{eq:mult}. For $f=0$ we have $X=\emptyset$, and all $2^{|\TT(S)|}$ subsets $A$ of $\TT(S)$ count.
\end{proof}

Many terms in \eqref{eq:mult} cancel. The next proposition is more convenient for computations by hand.

\begin{proposition}\label{prop:short}
Let $A$ be a set of twin pairs, let $P_A$ be the set of all $p\in P$ that are not setters of a pair in $A$, and let
$X\subseteq P_A$. Let $\mu_A(X)$ be the sum of $(-1)^{|S\setminus X|}e(P\setminus S^+)$ over all $S\subseteq P$ with
$X\subseteq S$ and $A\subseteq\TT(S)$. If $X$ is not an up-set of the poset $P_A$, then $\mu_A(X)=0$. If it is one, then
\[
  \mu_A(X)=\sum_B(-1)^{|B|}\,e\bigl(P\setminus(X\cup B)^+\bigr),
\]
where $B$ runs through the sets of maximal elements of $P_A\setminus X$ for which $(X\cup B)^+$ contains all pairs in $A$.
\end{proposition}

By Theorem~\ref{thm:mult} the multiplicity of $\sum_{p\in X}c_px_p$ is the sum of the numbers $\mu_A(X)$ over all $A$ with
$X\subseteq P_A$ and $\eps_A(p)=c_p$ for all $p\in X$, because $A\subseteq\TT(S)$ implies $S\subseteq P_A$.

\begin{proof}
The condition $A\subseteq\TT(S)$ means that $S\subseteq P_A$ and that $S^+$ contains all pairs in $A$. So for sets $S$ with
$X\subseteq S\subseteq P_A$ it depends only on $S^+$. Suppose that $X$ is not an up-set of $P_A$. Then there is an element
$q\in P_A\setminus X$ that is above an element of $X$. For $X\subseteq S\subseteq P_A$ the sets $S\cup\{q\}$ and
$S\setminus\{q\}$ generate the same up-set, so the terms of the sum cancel in pairs.

Now let $X$ be an up-set of $P_A$, and let $Q$ be the set of the maximal elements of $P_A\setminus X$. Consider the sets $S$ in
the sum for which $S\setminus X$ is not contained in $Q$. For such a set $S$ some elements of $Q$ are above an element of
$S\setminus X$. Let $q$ be the first of them in a fixed numbering of $Q$. Then $S\cup\{q\}$ and $S\setminus\{q\}$ generate the
same up-set. They lead to the same element $q$, because $q$ is not below any other element of $P_A\setminus X$. So these terms
cancel in pairs too. The sets $S=X\cup B$ with $B\subseteq Q$ are left.
\end{proof}

If $P$ is a rooted forest, then it has no twin pairs, so only $A=\emptyset$ occurs. The eigenvalues are the sums $x_X$ over the
up-sets $X$ of $P$ with the multiplicity $\sum_B(-1)^{|B|}e(P\setminus(X\cup B))$, where $B$ runs through the sets of maximal
elements of $P\setminus X$. This is \cite[Theorem 5.2]{AKS1}, where the multiplicity is written as a derangement number in the
lattice of up-sets.

\subsection{The coefficient \texorpdfstring{$-1$}{-1}}

\begin{proof}[Proof of Corollary~\ref{cor:conj}]
Any two different covers of an element form a twin pair. So by (d) an element has at most two covers.

For the second statement we show that both conditions are equivalent to the condition that $p$ is a flipper of some twin
pair. First, let $x_p$ have the coefficient $-1$ in an eigenvalue. By \eqref{eq:mult} we have $\eps_A(p)=-1$ for some $A$, so
$p$ is a flipper of a pair in $A$. Conversely, let $p$ be a flipper of $i\ge1$ twin pairs. The coefficients of $x_p$ in
the eigenvalues of $M$ are the eigenvalues of $G_p$, because we can put $x_p=1$ and all other weights equal to $0$. The set
$\TT(\{p\})$ consists of the $i$ twin pairs with the flipper $p$. So Proposition~\ref{prop:fix} gives $\tr(G_p)=0$ and
$\tr(G_p^2)=2^i\,e(P\setminus P_{\ge p})>0$. Hence the eigenvalues of $G_p$, which are $0$, $1$ or $-1$, have the sum $0$
and are not all $0$. So $-1$ is one of them.

Now let $p$ be a flipper of $\{b,c\}$. By Lemma~\ref{lem:ladder}, $\{b,c\}$ is a rung of $P_{>p}$. If it is the first rung,
then $b$ and $c$ are covers of $p$. Otherwise they are covers of the elements of the rung before it, and these are above
$p$. Conversely, if $q\ge p$ has two covers $b$ and $c$, then $\{b,c\}$ is a twin pair with the flipper $p$.
\end{proof}

\subsection{The monoid of the moves}

\begin{remark}\label{rem:monoid}
Let $\mathcal M$ be the monoid that is generated by the maps $G_p$ on $\LL(P)$. A finite monoid belongs to the class
$\mathbf{DO(Ab)}$ if its maximal subgroups are abelian and if for any two idempotents $e,f$ in the same $\mathcal J$-class the
product $ef$ is again an idempotent of this class. Almeida, Margolis, Steinberg and Volkov
\cite[Theorem 4.3 and Corollary 4.6]{AMSV} proved that a finite monoid of complex matrices can be brought to upper triangular
form if and only if it belongs to $\mathbf{DO(Ab)}$, and Steinberg \cite{St1}, \cite[Section 8.3]{St2} determined the eigenvalues
of random walks on such monoids. So by Theorem~\ref{thm:main}, $\mathcal M$ belongs to $\mathbf{DO(Ab)}$ if and only if $P$
satisfies (d). For the posets \eqref{eq:FL} this is due to Poznanovi\'c and Stasikelis \cite[Section 3]{PS2}.

That (d) implies $\mathbf{DO(Ab)}$, and with it (b), can also be seen directly. Let $e,f\in\mathcal M$ be idempotents in the same
$\mathcal J$-class, and let $S(e)$ be the set of all letters $p$ such that $G_p$ occurs in some product of moves that is equal to
$e$. Since $e=ee$, all letters of $S(e)$ occur in one such product. We have $f=aeb$ with $a,b\in\mathcal M$, so
$S(e)\subseteq S(f)$, and by symmetry $S(e)=S(f)$. If this set $S$ is empty, then $e=f=1$. Otherwise let $w\in\LL(P)$. In $w$ and in
$we$ the letters of $P\setminus S^+$ have the same order. By \eqref{eq:flip}, $e$ reverses the orientation of a pair in $\TT(S)$
either in all words or in none, and since $ee=e$, in none. So Lemma~\ref{lem:passes}(c), applied to $f=f^k$, gives $wef=wf$. Hence
$ef=f$.

Now let $g$ lie in the maximal subgroup with the identity $e$. Since $ge=g$ and $g^i=e$ for some $i$, $g$ is a product in which
exactly the letters of $S=S(e)$ occur. By Lemma~\ref{lem:passes}(c), applied to $e=e^k$, the word $wg=(wg)e$ is determined by the
order of the letters of $P\setminus S^+$ in $w$ and by the orientations in $wg$ of the pairs in $\TT(S)$. So $g$ is determined by
the set of those pairs in $\TT(S)$ whose orientation it reverses, and the subgroup is isomorphic to a subgroup of
$(\mathbb Z/2)^{|\TT(S)|}$.
\end{remark}

\section{Convex subposets}\label{sec:convex}

In this section $P$ is an arbitrary finite poset.

\begin{proposition}\label{prop:convex}
If $M^P$ has linear eigenvalues and $C$ is a convex subposet of $P$, then $M^C$ has linear eigenvalues.
\end{proposition}

\begin{proof}
Let $D$ be the set of all elements of $P$ that are below or equal to an element of $C$. We get $D$ from $P$ if we remove maximal
elements one after the other, and since $C$ is convex, it is an up-set of $D$. So it is enough to consider two cases: $C$ is an
up-set of $P$, or $C=P\setminus\{q\}$ with a maximal element $q$ of $P$. We use that every divisor of a product of factors $z-f$
with linear forms $f$ is, up to a constant factor, again such a product, because polynomial rings over $\CC$ have unique
factorization.

\emph{Up-sets.} Let $C$ be an up-set of $P$, and let $u$ be a linear extension of $P\setminus C$. By Lemma~\ref{lem:slide} we
have $(uv)G_p=u(vG_p)$ for all $v\in\LL(C)$ and $p\in C$. Put $x_p=0$ for all $p\notin C$. Then the rows of $M^P$ that belong
to the words $uv$ have nonzero entries only in the columns that belong to words of the same kind, and there they form the
matrix $M^C$. So $\det(z-M^C)$ divides $\det(z-M^P)$ for these weights. Hence $M^C$ has linear eigenvalues if $M^P$ has.

\emph{Removing a maximal element.} Let $q$ be a maximal element of $P$, let $D=P\setminus\{q\}$ and $d=e(D)$. We use two
matrices with entries $0$ and $1$. The matrix $J$ has rows $w\in\LL(P)$ and columns $u\in\LL(D)$, and the entry is $1$ if the
letters of $D$ occur in $w$ in the order $u$. The matrix $\Pi$ has rows $u\in\LL(D)$ and columns $w\in\LL(P)$, and the entry is $1$
if $w=uq$. Since $G_q$ moves $q$ to the end of the word, we have $G_q=J\,\Pi$, and $\Pi J$ is the identity matrix. Put
$G_D=\sum_{p\in D}x_pG_p$. Let $u\in\LL(D)$ and $p\in D$. In the word $uq$ all letters of $D$ stand before $q$. So by
Lemma~\ref{lem:slide} the letters of $D$ that $G_p$ relocates in $uq$ are those that it relocates in the word $u$ of $\LL(D)$, and in
$(uq)G_p$ the letters of $D$ have the order $uG_p$. This means that $\Pi\,G_DJ=M^D$.

The space $\CC^{\LL(P)}$ is the direct sum of the column space of $J$ and the kernel of $\Pi$. In a basis that consists of the
columns of $J$ and of a basis of the kernel of $\Pi$ the matrices $G_q$ and $G_D$ become
\[
  \begin{pmatrix}1&0\\0&0\end{pmatrix}\qquad\text{and}\qquad\begin{pmatrix}M^D&K_{12}\\K_{21}&K_{22}\end{pmatrix},
\]
where the entries of $K_{12},K_{21},K_{22}$ are linear forms in the weights $x_p$ with $p\in D$. Since $M^P=x_qG_q+G_D$, we get
\begin{equation}\label{eq:perturb}
  \det(x_q+z-M^P)=\det\begin{pmatrix}z-M^D&-K_{12}\\-K_{21}&x_q+z-K_{22}\end{pmatrix}.
\end{equation}
This is a polynomial in $x_q$ of degree $e(P)-d$ with the leading coefficient $\det(z-M^D)$. Now suppose that
$\det(z-M^P)=\prod_i(z-f_i)$ with linear forms $f_i=c_ix_q+g_i$, where $c_i\in\CC$ and $g_i$ is a linear form in the weights
$x_p$ with $p\in D$. Then the left side of \eqref{eq:perturb} is the product of the factors $(1-c_i)x_q+z-g_i$. So its
leading coefficient is, up to a constant factor, the product of the factors $z-g_i$ over all $i$ with $c_i=1$. Hence $M^D$
has linear eigenvalues.
\end{proof}

The last step is first-order perturbation theory, written with determinants. If $x_q$ is large compared with the other weights,
then $d$ of the eigenvalues of $M^P$ are close to $x_q$, and their differences to $x_q$ are close to the eigenvalues of $M^D$.

\begin{lemma}\label{lem:three}
The matrices $M^Y$, $M^H$ and $M^W$ do not have linear eigenvalues.
\end{lemma}

\begin{proof}
In each case we give the weight $0$ to all letters except two. If the matrix had linear eigenvalues, then every factor of its
characteristic polynomial for these weights would be a product of linear factors $z-f$, where $f$ is a linear form in the
remaining weights $x$ and $y$. In each case we find a factor for which this is not true.

\emph{The poset $Y$.} Let $x$ be the weight of $j$ and $y$ that of $c_1$. Every word begins with $j$. We write only the
indices of the other letters, so $123$ stands for $jc_1c_2c_3$. The map $G_j$ moves the first of these three letters to the
end, and $G_{c_1}$ moves $1$ to the end. Both maps commute with the exchange of $2$ and $3$. So $M$ maps the space of the column
vectors $g$ that change their sign under this exchange to itself. For example, the entry of $Mg$ at $213$ is
$x\,g(132)+y\,g(231)=-x\,g(123)+y\,g(231)$. In the coordinates $g(123),g(213),g(231)$ the matrix of $M$ on this space and its
characteristic polynomial are
\[
  \begin{pmatrix}0&0&x+y\\-x&0&y\\0&-x&y\end{pmatrix}\qquad\text{and}\qquad z^3-yz^2+xyz-x^2(x+y).
\]
Suppose that $z=ax+by$ with $a,b\in\CC$ is a zero of this polynomial. The coefficients of $y^3$ and $x^3$ give $b^3=b^2$ and
$a^3=1$. If $b=0$, then the coefficient of $x^2y$ gives $-a^2+a-1=0$, and it follows that $a^3=-1$. If $b=1$, then the
coefficient of $xy^2$ gives $3a-2a+1=0$, and again $a^3=-1$. Both contradict $a^3=1$.

\emph{The poset $H$.} Let $x$ be the weight of $j$ and $y$ that of $b$. There are three words, $jbcd$, $jbdc$ and $jcbd$. The map
$G_j$ sends them to $jcbd$, $jbcd$ and $jbdc$, and $G_b$ sends them to $jcbd$, $jbcd$ and $jcbd$. So
\[
  M=\begin{pmatrix}0&0&x+y\\x+y&0&0\\0&x&y\end{pmatrix},\qquad\det(z-M)=(z-x-y)(z^2+xz+x^2+xy).
\]
The discriminant $-x(3x+4y)$ of the second factor is not a square in $\CC[x,y]$, so this factor is irreducible.

\emph{The poset $W$.} Let $x$ be the weight of $j$ and $y$ that of $j'$. The letter $j$ is stopped by the first of the letters
$b$ and $c$, and this letter goes to the end. The letter $j'$ is stopped by the first of $b$ and $c'$, and this letter goes to
the end. We divide the words into four classes according to the order of $b,c,c'$: in class 1 the letter $b$ is the first
of the three, in class 2 it is the last, in class 3 the order is $cbc'$, and in class 4 it is $c'bc$. The map $G_j$ sends the
classes $1,2,3,4$ to the classes $2,4,1,2$, and $G_{j'}$ sends them to $2,3,2,1$. So $M$ maps the space of the column vectors that
are constant on each class to itself. There it acts as the first of the matrices
\[
  \begin{pmatrix}0&x+y&0&0\\0&0&y&x\\x&y&0&0\\y&x&0&0\end{pmatrix},\qquad z(z-x-y)(z^2+(x+y)z+2xy),
\]
and the polynomial on the right is its characteristic polynomial. The discriminant $x^2-6xy+y^2$ of the last factor is not a
square in $\CC[x,y]$, so this factor is irreducible.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proposition}\label{prop:step}
If no convex subposet of $P$ is isomorphic to $Y$, $H$ or $W$, then any two different twin pairs of $P$ are disjoint.
\end{proposition}

\begin{proof}
\emph{Step 1. Every element of $P$ has at most two covers.} An element and three of its covers form a convex subposet that is
isomorphic to $Y$.

\emph{Step 2. If $b$ and $c$ are two different covers of $p$, then $P_{>b}=P_{>c}$.} Let $d$ be a cover of $b$. We show that
$d>c$. We have $d\ne c$, and $d$ is not below $c$, because $p<b<d$ and $c$ covers $p$. Suppose that $c$ and $d$ are incomparable.
Then the subposet $\{p,b,c,d\}$ is isomorphic to $H$. It is also convex. Indeed, let $p<q<d$. Then $q$ is above or equal to a
cover of $p$. By Step 1 this is $b$ or $c$, and it is not $c$, because $c$ is not below $d$. From $b\le q<d$ we get $q=b$,
because $d$ covers $b$. So we have a contradiction. Hence all covers of $b$ are above $c$, and $P_{>b}\subseteq P_{>c}$. The
other inclusion follows by symmetry.

\emph{Step 3. For every $p\in P$ the poset $P_{>p}$ is a ladder.} We use induction on the number of its elements. If it is empty,
there is nothing to show. If $p$ has only one cover $b$, then $P_{>p}=\{b\}\oplus P_{>b}$. If it has two covers $b$ and $c$, then
$P_{>p}=\{b,c\}\oplus P_{>b}$ by Step 2. By the induction hypothesis $P_{>b}$ is a ladder.

\emph{Step 4.} Suppose that $\{b,c\}$ and $\{b,c'\}$ are twin pairs with $c\ne c'$. Let $p$ be maximal among the common lower bounds
of $b$ and $c$, and $p'$ maximal among those of $b$ and $c'$. By Step 3, $\{b,c\}$ is a rung of the ladder $P_{>p}$. It is the first
rung, because the elements of the rungs before it are common lower bounds of $b$ and $c$ above $p$. So $b$ and $c$ are covers of
$p$, and $P_{>b}=P_{>c}$. In the same way, $b$ and $c'$ are covers of $p'$, and $P_{>b}=P_{>c'}$.

The elements $c$ and $c'$ are incomparable, because $c<c'$ would give $c'\in P_{>c}=P_{>b}$ and $c'<c$ would give
$c\in P_{>c'}=P_{>b}$. So $b,c,c'$ are pairwise incomparable, and they cannot all lie in one ladder. Hence $p$ is not below $c'$, and
$p'$ is not below $c$. Since $p'<c'$ and $p<c$, it follows that neither $p\le p'$ nor $p'\le p$. Moreover, $c'\le p$ would give
$c'<b$, and $c\le p'$ would give $c<b$. So $p$ and $c'$ are incomparable, and so are $p'$ and $c$. Therefore the subposet
$\{p,p',b,c,c'\}$ is isomorphic to $W$, with $p$ and $p'$ in the places of $j$ and $j'$. It is convex, because $b$ and $c$ cover
$p$, and $b$ and $c'$ cover $p'$. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:triangular} shows that (d) implies (b). If (b) holds, then in a suitable basis $M^P$ is a triangular
matrix with linear forms on the diagonal, and we get (a). If (a) holds, then by Proposition~\ref{prop:convex} all convex
subposets of $P$ have linear eigenvalues, so by Lemma~\ref{lem:three} none of them is isomorphic to $Y$, $H$ or $W$. This is (c).
By Proposition~\ref{prop:step}, (c) implies (d).
\end{proof}

\section{Examples and complements}\label{sec:complements}

\subsection{An example}\label{sec:example}

The poset $P_0$ in Figure~\ref{fig:posets} has the twin pairs $\{2,3\}$, with the flipper $1$ and the setters $2,3$, and
$\{4,5\}$, with the flippers $1,2,3$ and the setters $4,5,6$. So it satisfies (d). It is not one of the posets \eqref{eq:FL}, and
its Hasse diagram is not contained in that of a poset $A_k\oplus A_2$. Table~\ref{tab:example} shows its eigenvalues.

\begin{table}[ht]
\centering
\begin{tabular}{lc@{\hspace{2.5em}}lc@{\hspace{2.5em}}lc}
\toprule
eigenvalue & mult. & eigenvalue & mult. & eigenvalue & mult.\\
\midrule
$x_1+x_2+x_3+x_4+x_5+x_6$ & $1$ & $x_4+x_5$ & $3$ & $-x_1-x_2-x_3$ & $1$\\
$x_2+x_3+x_4+x_5$ & $1$ & $x_4$ & $2$ & $-x_2-x_3$ & $1$\\
$-x_1+x_4+x_5+x_6$ & $1$ & $x_1$ & $1$ & $-x_2$ & $1$\\
$x_2+x_4+x_5$ & $1$ & $0$ & $3$ & $-x_3$ & $1$\\
$x_3+x_4+x_5$ & $1$ & & & & \\
\bottomrule
\end{tabular}
\caption{The $18$ eigenvalues of $M^P$ for the poset $P_0$, with their multiplicities.}
\label{tab:example}
\end{table}

For example, take $f=x_1$ in Proposition~\ref{prop:short}. We need $\eps_A(1)=1$, so $A$ is empty or contains both twin pairs.
The empty set $A$ contributes $0$, because $\{1\}$ is not an up-set of $P_0$. If $A$ contains both twin pairs, then all elements
except $1$ are setters, so $P_A=\{1\}$. Only $B=\emptyset$ occurs, and the multiplicity is $e(\{6\})=1$.

\subsection{Posets inside \texorpdfstring{$A_k\oplus A_2$}{Ak + A2}}\label{sec:height2}

Let $P$ be a poset as in Conjecture~\ref{conj:PS}. It consists of two elements $a$ and $b$ and a set $E$ of $k$ further
elements, and all its relations are of the form $p<a$ or $p<b$ with $p\in E$. Let $E_0$, $E_a$, $E_b$, $E_{ab}$ be the sets
of the elements of $E$ that are below neither $a$ nor $b$, only below $a$, only below $b$, and below both, and let $k_0$,
$k_a$, $k_b$, $k_{ab}$ be the numbers of their elements. So $\alpha=k_a+k_{ab}$ elements are below $a$, and
$\beta=k_b+k_{ab}$ are below $b$. For $0\le j\le l$ let $\delta(l,j)=\sum_{i=0}^j(-1)^i\binom ji(l-i)!$ be the number of
permutations of $l$ letters that fix none of $j$ given letters. We read $j\,\delta(l,j-1)$ as $0$ if $j=0$.

\begin{proposition}\label{prop:height2}
The eigenvalues of $M^P$ are the following linear forms, with the given multiplicities, which can be $0$.
\begin{enumerate}
\item[(i)] $x_U+x_a+x_b$ for $U\subseteq E$, with multiplicity $\delta(k-|U|,k-|U|)$.
\item[(ii)] $x_V+x_a$ for $V\subseteq E_0\cup E_a$, with multiplicity $\frac j{\beta+1}\,\delta(k-|V|,j-1)$, where
$j=k_0+k_a-|V|$, and $x_V+x_b$ for $V\subseteq E_0\cup E_b$, with multiplicity $\frac j{\alpha+1}\,\delta(k-|V|,j-1)$, where
$j=k_0+k_b-|V|$.
\item[(iii)] $x_U-x_V$ for $U\subseteq E_0$ and $\emptyset\ne V\subseteq E_{ab}$, with multiplicity
$\delta(k-|U|-|V|,\,k_0+k_{ab}-|U|-|V|)$.
\item[(iv)] $x_U$ for $U\subseteq E_0$, where $U=\emptyset$ gives the eigenvalue $0$, with multiplicity
\[
  \Bigl(\frac1{\alpha+1}+\frac1{\beta+1}\Bigr)\frac j{k-k_0+2}\;\delta(k-|U|+1,\,j-1)+\delta(k-|U|,\,j+k_{ab}),\qquad j=k_0-|U| .
\]
\end{enumerate}
\end{proposition}

If exactly one relation of $A_k\oplus A_2$ is missing, this is \cite[Theorem 27]{PS1}.

\begin{proof}
The only possible twin pair is $t=\{a,b\}$. Its flippers are the elements of $E_{ab}$, and its setters are $a$, $b$ and the
elements of $E_a\cup E_b$. So the multiplicity of $x_U-x_V$ in (iii) is $\mu_{\{t\}}(U\cup V)$, and the multiplicity of $x_X$
is $\mu_\emptyset(X)$, to which $\mu_{\{t\}}(X)$ is added if $X\subseteq E_0$ and $E_{ab}\ne\emptyset$.

For $A=\{t\}$ the poset $P_A=E_0\cup E_{ab}$ is an antichain, and $P\setminus(X\cup B)^+$ is an antichain with $k-|X|-|B|$
elements. If $X$ contains an element of $E_{ab}$, then all $B\subseteq P_A\setminus X$ are allowed in
Proposition~\ref{prop:short}, and we get (iii). If $X\subseteq E_0$, then only those $B$ are allowed that contain an element
of $E_{ab}$, and we get
\begin{equation}\label{eq:second}
  \mu_{\{t\}}(X)=\delta(k-|X|,\,k_0-|X|+k_{ab})-\delta(k-|X|,\,k_0-|X|).
\end{equation}

Now let $A=\emptyset$, and let $X$ be an up-set of $P$. If $a,b\in X$, then $P\setminus X$ is an antichain, and we get (i).
Let $X=V\cup\{a\}$ with $V\subseteq E_0\cup E_a$. The maximal elements of $P\setminus X$ are $b$ and the $j$ elements of
$(E_0\cup E_a)\setminus V$. Let $B$ contain $i$ of these $j$ elements, and let $g=k-|V|-i=j-i+\beta$. Then
$e(P\setminus(X\cup B))$ is $g!$ if $b\in B$, and $(g+1)!/(\beta+1)$ if $b\notin B$, because then $b$ has to stand behind
$\beta$ given letters. The difference is $g!\,(j-i)/(\beta+1)$. Since $\binom ji(j-i)=j\binom{j-1}i$, we get
\[
  \mu_\emptyset(X)=\sum_{i=0}^j(-1)^i\binom ji\frac{j-i}{\beta+1}\,(k-|V|-i)!=\frac j{\beta+1}\,\delta(k-|V|,j-1).
\]
This is the first half of (ii), and the second half follows in the same way.

Finally, let $X=U\subseteq E_0$, and put $j=k_0-|U|$, $l=k-k_0$ and $\lambda=\frac1{\alpha+1}+\frac1{\beta+1}$. The maximal
elements of $P\setminus X$ are $a$, $b$ and the $j$ elements of $E_0\setminus U$. Let $B$ contain $i$ of these $j$ elements,
and let $g=k-|U|-i=j-i+l$. Then $e(P\setminus(X\cup B))$ is $g!$ if $a,b\in B$. It is $(g+1)!/(\alpha+1)$ if $B$ contains
only $b$, and $(g+1)!/(\beta+1)$ if it contains only $a$. If $a,b\notin B$, it is $\lambda\,(g+2)!/(l+2)$. Indeed, if we
delete the letters in $E_0$ from such a word, then a word with $l+2$ letters is left, which ends with $b$ or with $a$. There
are $(l+1)!/(\alpha+1)$ words of the first kind and $(l+1)!/(\beta+1)$ of the second kind, and each of them comes from
$(g+2)!/(l+2)!$ words. With their signs the four numbers have the sum
\[
  \frac{\lambda\,(g+2)!}{l+2}-\lambda\,(g+1)!+g!=\frac{\lambda\,(j-i)}{l+2}\,(g+1)!+g! .
\]
As before we get $\mu_\emptyset(X)=\frac{\lambda j}{l+2}\,\delta(k-|U|+1,j-1)+\delta(k-|U|,j)$, and with \eqref{eq:second}
this gives (iv).
\end{proof}

\subsection{Which posets satisfy the conditions?}\label{sec:doubling}

The posets in Theorem~\ref{thm:main} are obtained from rooted forests by doubling some of the elements. Let $F$ be a rooted
forest and let $Z$ be a set of elements of $F$ that are not minimal. Replace every $z\in Z$ by two incomparable elements $z'$
and $z''$. For every element $q$ of $F$ whose cover is some $z\in Z$ decide whether $q$, or both $q'$ and $q''$ if $q\in Z$, shall
be below $z'$ only, below $z''$ only, or below both, such that for each $z\in Z$ the last case occurs at least once. All other
covering relations of $F$ are kept, and $P$ is the poset that is generated by these relations.

\begin{proposition}\label{prop:doubling}
The posets that arise in this way are exactly the posets that satisfy (d).
\end{proposition}

\begin{proof}
Let $P$ arise in this way. The two copies $z'$ and $z''$ of an element of $Z$ have the same elements above them, and the
elements of $F$ above a given element form a chain. So two incomparable elements of $P$ with a common lower bound are the two
copies of one element of $Z$, and (d) holds. Conversely, let $P$ satisfy (d). By Lemma~\ref{lem:ladder}(b) the two elements
of a twin pair have the same elements above them. So we get a poset $F$ if we identify the two elements of every twin pair. By
Lemma~\ref{lem:ladder}(a) the elements of $F$ above a given element form a chain. So $F$ is a rooted forest, and $P$ arises
from $F$ as described.
\end{proof}

Table~\ref{tab:numbers} shows how many posets satisfy the conditions. The first row is the sequence
\href{https://oeis.org/A000112}{A000112} in the On-Line Encyclopedia of Integer Sequences. The last row is the sequence
\href{https://oeis.org/A000081}{A000081}, because the rooted forests with $n$ elements correspond to the rooted trees with
$n+1$ elements.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrrrrr}
\toprule
$n$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
\midrule
all posets & $1$ & $2$ & $5$ & $16$ & $63$ & $318$ & $2045$ & $16999$\\
linear eigenvalues & $1$ & $2$ & $5$ & $14$ & $41$ & $129$ & $415$ & $1382$\\
rooted forests & $1$ & $2$ & $4$ & $9$ & $20$ & $48$ & $115$ & $286$\\
\bottomrule
\end{tabular}
\caption{The number of posets with $n$ elements up to isomorphism, the number of those for which $M^P$ has linear eigenvalues,
and the number of rooted forests among these.}
\label{tab:numbers}
\end{table}

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, and run for less
than a minute each. The proofs do not use them.

The program \file{verify.py} lists all posets with at most $6$ elements and checks that (c) and (d) agree on them. For those
that satisfy (d) and have at most $180$ linear extensions it compares $\det(z-M)$ with the product of the factors in
Theorem~\ref{thm:mult} at a random point modulo the prime $2^{61}-1$. For $175$ posets that violate (d), among them all of
those with at most $5$ elements, it shows that the eigenvalues are not linear. It also checks Corollary~\ref{cor:conj},
Lemma~\ref{lem:three}, Table~\ref{tab:example}, and Proposition~\ref{prop:height2} for $k\le4$. The program
\file{second\_check.py} shares no code with the first one. It counts the posets of Section~\ref{sec:doubling}, decides (b) for
all posets with at most $5$ elements, and tests Propositions~\ref{prop:fix} and~\ref{prop:short}, Remark~\ref{rem:monoid},
and the leading coefficient of \eqref{eq:perturb}.

\section{Questions}

If $P$ is a disjoint union of chains, then the multiplicities count the linear extensions without fixed points of certain
subposets \cite[Theorem 5.3]{AKS1}. Is there a similar description of $\mu(f)$ as a number of words for all posets in
Theorem~\ref{thm:main}? For ladders $M^P$ is diagonalizable, but in general not for rooted forests \cite[Section 3]{PS1}. For
which posets in Theorem~\ref{thm:main} is it diagonalizable? Ayyer, Klee and Schilling \cite[Section 8]{AKS2} define the
promotion chain more generally on a set of permutations, where $\tau_i$ exchanges two neighbors if the result lies in the set.
For which sets of permutations are the eigenvalues linear?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}